\documentclass{article}
\usepackage[english]{babel}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\DeclareMathOperator{\supp}{Supp}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\ord}{ord}
\newcommand{\rodd}{\rad_{\mathrm{odd}}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\title{A conditional proof of Tian's conjecture\\ for three primes}
\author{Timothy DeLise}
\date{}

\hypersetup{pdftitle={A conditional proof of Tian's conjecture for three primes},
  pdfauthor={Timothy DeLise}}

\begin{document}
\maketitle

\begin{abstract}
We consider triangular numbers whose prime divisors form a prescribed set of three primes. We prove that at most three such numbers exist when the set contains 2. For three odd primes we prove the same sharp bound assuming a rational case of the cyclic height inequality stated by Hotta. The key step assigns a prime to each solution. Repetition of a prime forces a small multiplicative subgroup modulo the product of the other two primes. Counting integers in this subgroup gives an upper bound that conflicts with a lower bound for the radical of a neighbour of a prime power or twice a prime power. An exhaustive calculation proves the bound without the height assumption for indices satisfying $n+1<2^{1200}$.
\end{abstract}

\section{Introduction}

Put $T_n=n(n+1)/2$ for $n\ge1$. Write $\supp(u)$ for the set of prime divisors of a positive integer $u$, and write $\rad(u)$ and $\rodd(u)$ for the products of its distinct prime divisors and its distinct odd prime divisors, respectively. Define
\[
  N(S)=\#\{n\ge1:\supp(T_n)=S\}.
\]
Tian conjectured that $N(S)\le |S|$ for every nonempty finite set $S$ of primes \cite[Section 1, conjecture (3)]{ZPFT}. Indeed, $1^3+\cdots+n^3=T_n^2$, and the positive exponents in the original formulation are uniquely determined by $n$. Every prime of $S$ must occur.

\begin{theorem}\label{thm:main}
Let $S$ consist of three distinct primes.
\begin{enumerate}
\item If $2\in S$, then $N(S)\le3$.
\item If $2\notin S$, at most three indices $n$ with $n+1<2^{1200}$ satisfy $\supp(T_n)=S$.
\item If $2\notin S$, assume the cyclic height inequality of \cite[Theorem 2.1]{Hotta} in the specialization of Section~\ref{sec:height}. Then $N(S)\le3$ without a size restriction.
\end{enumerate}
\end{theorem}

Zeng, Pint\'er, Fu and Tian \cite[Theorem 1]{ZPFT} determined all solutions for several individual sets, including $\{2,3,5\}$ and $\{2,3,7\}$. Their Theorem 4(2) gives an upper bound of six for the related problem with $n(n+1)$ in place of $T_n$. The distinction matters when $n(n+1)$ is divisible by 2 exactly once. Turan's announced result \cite{Turan} concerns the two-prime case. We give all elementary arguments needed here.

The first part is elementary. The second and third parts use the finite calculation of Section~\ref{sec:finite}. The third part is conditional throughout. Both kinds of support attain the bound. Direct calculation gives
\[
\begin{array}{c|r r r|r r r}
 S & \multicolumn{3}{c|}{n} & \multicolumn{3}{c}{T_n} \\ \hline
 \{2,3,5\}&15&24&80&120&300&3240\\
 \{3,5,7\}&14&125&4374&105&7875&9568125
\end{array}
\]
For instance, $4374=2\cdot3^7$ and $4375=5^4\cdot7$. We do not classify all sets attaining equality.

Here is the idea for odd $S$. The odd member of $n,n+1$ and half the even member split the three primes between two coprime factors. Exactly one factor is a prime power, say $p^a$. We assign $p$ to the solution. Four solutions would repeat an assigned prime. Writing $M$ for the product of the other two primes, we show that a repetition produces a number $Z=p^L$ or $2p^L$ with $L\ge4$ and a neighbour $N=Z\pm1$, $4\nmid N$, such that
\begin{equation}\label{eq:obstruction}
 Z\ge2^{1200},\qquad
 \log_2\rodd(N)=\log_2 M\le1+\sqrt{2\log_2 Z}.
\end{equation}
This is an unconditional, computer-assisted obstruction. We isolate the only estimate needed to finish the proof.

\begin{hypothesis}\label{hyp:rad}
For an odd prime $p$, an integer $L\ge4$, and $Z\in\{p^L,2p^L\}$ with $Z\ge2^{1200}$, suppose $N$ is one of $Z-1,Z+1$ and $4\nmid N$. Then
\[
                 \rodd(N)\ge Z^{1/24}.
\]
\end{hypothesis}

For $h\ge1200$ one has $1+\sqrt{2h}<h/24$. At the endpoint this follows from $2400<49^2$, and the difference $h/24-1-\sqrt{2h}$ is increasing. Thus Hypothesis~\ref{hyp:rad} excludes \eqref{eq:obstruction}. Section~\ref{sec:height} derives the hypothesis from the stated cyclic inequality and gives an alternative sufficient input. All logarithms without a subscript are natural.

\section{The elementary cases}\label{sec:elem}

We use $v_s$ for the exponent of the prime $s$.

\begin{lemma}\label{lem:quot}
Let $B\ge2$ and $m\ge1$ be integers. If an odd prime $s$ divides $B-1$, then
\[
 v_s\left(\frac{B^m-1}{B-1}\right)=v_s(m).
\]
The same assertion holds with plus signs when $s\mid B+1$ and $m$ is odd.
\end{lemma}
\begin{proof}
For a multiplier coprime to $s$, the geometric sum reduces to the multiplier modulo $s$. For multiplier $s$, expanding at $B=1$ shows that the quotient is $s$ modulo $s^2$. Factoring the multiplier into its $s$-part and its prime-to-$s$ part gives the formula by iteration. Replacing $B$ by $-B$ gives the second assertion.
\end{proof}

In particular, if $m>1$ and the quotient is odd with all its prime divisors already dividing the denominator, then it divides $m$. The minus quotient exceeds $m$. For odd $m\ge3$ the plus quotient also exceeds $m$ except when $(B,m)=(2,3)$. Indeed it is at least $B^{m-2}(B-1)+1$, by grouping consecutive terms of the alternating sum.

\begin{lemma}\label{lem:odd}
For a fixed odd prime $p$ and a fixed nonempty set of odd primes, at most one pair $(a,\eps)$ with $a\ge1$ and $\eps\in\{-1,1\}$ gives $p^a+\eps$ with that odd support and $v_2(p^a+\eps)=1$.
\end{lemma}
\begin{proof}
For the minus sign $a$ must be odd. The order of $p$ at every odd support prime is therefore odd, whereas the plus sign forces even orders. Hence two solutions must have the same sign.

Suppose their exponents are $u<v$, and put $g=\gcd(u,v)$. In the minus case all support primes divide $p^g-1$. In the plus case the order $d$ at any support prime divides $2u$ but not $u$, so $v_2(d)=1+v_2(u)=1+v_2(v)$. Thus $u/g,v/g$ are odd, and $d\mid 2g$ but $d\nmid g$. It follows that $p^g$ is $-1$ at that prime. In either case $v/g$ is odd. The quotient $(p^v+\eps)/(p^g+\eps)$ is odd and every one of its prime factors divides the denominator. Apply Lemma~\ref{lem:quot} with $B=p^g$ and $m=v/g>1$ to obtain a contradiction.
\end{proof}

\begin{proposition}\label{prop:two}
If $S=\{2,p,q\}$ with $p,q$ distinct odd primes, then $N(S)\le3$.
\end{proposition}
\begin{proof}
Here $4\mid n(n+1)$, so the undivided product has the same support. The two consecutive integers exceed 1 and are coprime. One is a prime power. We show that each possible base occurs at most once.

\emph{Base 2.} We require $2^a\pm1$ to have support $\{p,q\}$ with $a\ge2$. Suppose first that the same sign occurs at $u<v$, and put $g=\gcd(u,v)$. In the minus case both primes divide $2^g-1$. The quotient at multiplier $v/g$ is odd even when $v/g$ is even, so Lemma~\ref{lem:quot} rules this out. In the plus case the preceding order argument gives $u/g,v/g$ odd and both primes divide $2^g+1$. The only quotient exception requires $g=1$ and $v=3$, forcing $u=1$ since $u$ is odd.

Now write the two signs as $2^u-1$ and $2^v+1$, with no ordering assumed. All prime divisors of $2^u-1$ give orders of 2 having the same positive 2-valuation, namely $1+v_2(v)$. Any odd divisor $m>1$ of $u$ contributes a prime of $2^m-1$ with odd order. Thus $u$ is a power of two. If $4\mid u$, the orders at 3 and 5 are 2 and 4, respectively, which is impossible. For $u=2$ there is only one prime divisor.

\emph{Odd base.} By symmetry consider $p^a\pm1=2^b q^c$, with $b\ge2$ and $c\ge1$. For a plus solution $\ord_q(p)=2a$. Otherwise it is $2d$ for $d\mid a$ with $a/d>1$ odd. The odd quotient $(p^a+1)/(p^d+1)$ is supported on $q$, contradicting Lemma~\ref{lem:quot}. Hence there is at most one plus solution.

For minus solutions $u<v$ put $g=\gcd(u,v)$ and $B=p^g$. Then $q\mid B-1$. Any odd prime $\ell\mid v/g$ gives the impossible odd quotient $(B^\ell-1)/(B-1)$, whose only possible prime divisor is $q$. If $4\mid v/g$, then $B^2+1$ divides $p^v-1$, is $2$ modulo 8 and exceeds 2. Its odd prime factors differ from $q$ since $B\equiv1\pmod q$. Thus $v/g=2$, whence $u=g$ and $v=2u$. But $p^u+1$ is then a power of two since $q\mid p^u-1$, contradicting $4\mid p^u-1$.

Finally a plus solution at $d$ and a minus solution at $a$ imply $2d\mid a$. The factor $p^d-1$ of $p^a-1$ is coprime to $q$, so it is a power of two. As $4\mid p^d+1$, this forces $p^d-1=2$, leaving no odd factor in $p^d+1$.
\end{proof}

\begin{corollary}
For distinct odd primes $p,q$, at most five positive integers $n$ satisfy $\supp(n(n+1))=\{2,p,q\}$. This is sharp.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:two} covers $4\mid n(n+1)$. Otherwise the odd entry is a power of $p$ or $q$, since an even entry equal to 2 is impossible here. Lemma~\ref{lem:odd} gives at most one solution for each choice. For $p=3,q=5$ the indices $5,9,15,24,80$ all work.
\end{proof}

\section{A repeated prime and a small subgroup}\label{sec:group}

Let $S=\{p,q,r\}$ be a set of odd primes. When $\supp(T_n)=S$, the even member of $n,n+1$ has 2-valuation one. Divide it by 2. The resulting pair consists of coprime odd integers greater than 1, since $n=1,2$ are impossible. Their prime supports partition $S$ into a singleton and a pair. Assign $p$ to this solution if $\{p\}$ is the singleton.

There are two possibilities, according to whether the power of $p$ comes from the odd entry or from the even entry. With all exponents positive they are
\begin{align}
 p^a\pm1 &= 2q^b r^c, \tag{A}\label{eq:A}\\
 2p^a\pm1 &= q^b r^c. \tag{B}\label{eq:B}
\end{align}
A choice of type, sign and $p^a$ determines the two consecutive entries and hence $n$. Lemma~\ref{lem:odd} permits at most one solution of type~\eqref{eq:A} for each assigned prime. Two solutions of type~\eqref{eq:B} with the same $p^a$ would give numbers differing by 2 both divisible by $qr$, which is impossible.

\begin{lemma}\label{lem:repeat}
Suppose $p$ is assigned twice and put $M=qr$. Choose $L,k,Z$ as follows.
\begin{enumerate}
\item For one solution of each type, take $L$ from \eqref{eq:A} and put $k=L$, $Z=p^L$.
\item For two solutions of type~\eqref{eq:B}, denote their exponents at $p$ by $a<L$ and put $k=L-a$, $Z=2p^L$.
\end{enumerate}
Then $4\le k\le L$, and for one neighbour $N=Z\pm1$ we have $4\nmid N$, $\rodd(N)=M$ and
\begin{equation}\label{eq:orders}
 p^k\equiv\pm1\pmod M,\qquad 2\in\langle p,-1\rangle\pmod M,
 \qquad 2^k\equiv\pm1\pmod M.
\end{equation}
Moreover, with $h=\log_2 Z$,
\begin{equation}\label{eq:group}
                 \log_2 M\le1+\sqrt{2h}.
\end{equation}
\end{lemma}
\begin{proof}
Choose the neighbour in the equation defining $L$. In a mixed pair we use \eqref{eq:A} even if the exponent in \eqref{eq:B} is larger. For such a pair the first congruence in \eqref{eq:orders} follows from \eqref{eq:A}. In the second case divide the two congruences $2p^a\equiv\pm1$ and $2p^L\equiv\pm1$ modulo $M$. In either case a solution of type~\eqref{eq:B} gives $2\equiv\pm p^{-a'}\pmod M$ for some $a'$. Raising to the $k$th power gives the last congruence. Since $M\ge15$, the numbers $2^k\pm1$ are too small for $1\le k\le3$.

In the group $(\Z/M\Z)^\times/\{\pm1\}$ the subgroup generated by the class of $p$ contains the class of 2 and has order at most $k$. The integers
\[
                    2^i p^j<M/2,\qquad i,j\ge0,
\]
represent distinct elements of that subgroup. Indeed, two such positive integers cannot sum to $M$, and equality forces equal exponent pairs by unique factorization.

The number of pairs is at least the area of the triangle in the nonnegative quadrant given by $x\log 2+y\log p<\log(M/2)$. To see this, round both coordinates down. Each resulting pair is counted and the associated unit squares cover the triangle. Consequently
\[
  \frac{\log^2(M/2)}{2\log 2\log p}\le k,\qquad
  k\log p\le L\log p\le\log Z.
\]
These inequalities give \eqref{eq:group}.
\end{proof}

\section{Finite exclusion}\label{sec:finite}

\begin{proposition}\label{prop:finite}
The repetition in Lemma~\ref{lem:repeat} is impossible if $p^L<2^{1200}$.
\end{proposition}
\begin{proof}
We describe two exhaustive integer calculations. In both, the signs of separate tests may be chosen independently. This enlarges the search. Write $Y=q^b r^c$ in the selected equation of exponent $L$.

\subsection*{Exponents from 4 to 80}
For each $4\le j\le80$ and each sign, take all unordered pairs of distinct primes dividing the same integer $2^j\pm1$. For each pair record its least such $j$, denoted by $k_0$. By \eqref{eq:orders}, every required pair occurs. Also $k_0$ is the order of the class of 2 modulo $qr$ up to sign. Thus $k_0\mid L$ in the mixed case and $k_0\le L-a<L$ for two solutions of type~\eqref{eq:B}.

Enumerate $Y=q^b r^c<2^{1202}$ with $b,c\ge1$ for each pair. This upper limit exceeds both $(p^L+1)/2$ and $2p^L+1$. For each $Y$ test the following possibilities for $x=p^L$, retaining only odd $x$.
\[
\begin{array}{c|c|c}
\text{Selected type}&x&\text{Exponents tested}\\ \hline
 A&2Y-1,\ 2Y+1&4\le L\le80,\quad k_0\mid L\\
 B&(Y-1)/2,\ (Y+1)/2&k_0<L\le80
\end{array}
\]
Testing all positive integral $L$th powers also admits composite bases. Among 769 pairs and $15\,289\,000$ products $Y$, there were 59 odd perfect-power occurrences before the exponent restrictions. None was an $L$th power for an eligible $L$.

\subsection*{Exponents at least 81}
Here $p<2^{1200/81}<32768$. For each odd prime below 32768, start at $L=81$ and increase $L$ while $p^L<2^{1200}$. Say that $u$ is covered by $v$ if $\supp(u)\subseteq\supp(v)$. Repeatedly divide $u$ by $\gcd(u,v)$ until $u=1$ or the gcd is 1. Coverage holds precisely when $u$ reaches 1.

For each sign take $u=(p^L\pm1)/2$. If $u$ is odd, test whether either $2^L-1$ or $2^L+1$ covers $u$. For the second type take $u=2p^L\pm1$ and test coverage by $2^j-1$ or $2^j+1$ for each $4\le j<L$. The necessary coverage follows from $M\mid 2^k\pm1$ and $\supp(Y)=\{q,r\}$. The calculation gives
\[
\begin{array}{lr}
\text{Pairs }(p,L)&40\,864\\
\text{Mixed candidates after the parity test}&40\,864\\
\text{Double-type choices }(p,L,\text{sign},j)&8\,524\,052\\
\text{Successful coverage tests}&0
\end{array}
\]
Thus neither form of repetition survives. Appendix~\ref{sec:checks} gives reproduction details and cross-checks.
\end{proof}

\begin{corollary}\label{cor:reduce}
Parts 1 and 2 of Theorem~\ref{thm:main} hold. Hypothesis~\ref{hyp:rad} implies the unrestricted three-prime bound.
\end{corollary}
\begin{proof}
Part 1 is Proposition~\ref{prop:two}. For odd $S$, among four distinct indices there are two assigned the same prime. The selected power $p^L$ is at most the larger of the two values of $n+1$, so Proposition~\ref{prop:finite} gives part 2. Without any bound on the indices, the proposition gives $Z\ge p^L\ge2^{1200}$. Lemma~\ref{lem:repeat} now gives \eqref{eq:obstruction}, which contradicts Hypothesis~\ref{hyp:rad}.
\end{proof}

\section{The height estimate}\label{sec:height}

We state exactly which part of the external inequality we assume. This also separates the elementary reduction from the analytic input. Hotta \cite[Section 2]{Hotta} attributes the cyclic inequality to OpenAI \cite{OpenAI}. We use the printed statement in \cite[Theorem 2.1]{Hotta}.

\subsection{A rational specialization}

At a prime $s$ normalize $v=v_s$ by $v(s)=1$ and put $v(0)=+\infty$. We use only the restriction to the integers of each jet $D$ in \cite[Section 2.1]{Hotta}. For integers $x,y$ the defining inequalities give
\begin{align*}
 v(D(x+y)-Dx-Dy)&\ge\min(v(x),v(y)),\\
 v(D(xy)-xDy-yDx)&\ge v(x)+v(y).
\end{align*}
Consequently for every nonzero integer $u$,
\begin{equation}\label{eq:jet}
              v(Du)\ge\max(0,v(u)-1).
\end{equation}
Indeed the product condition at $1\cdot1$ gives $v(D1)\ge0$. The sum condition at $0+0$ gives $D0=0$, hence $D(-1)$ is integral by considering $1+(-1)$. Induction gives integrality on all integers. Applying the product condition repeatedly to $s^m$ gives $v(D(s^m))\ge m-1$ for $m\ge1$. Multiplying by a unit proves \eqref{eq:jet}, as in \cite[Section 3.1]{Hotta}.

Let $t$ be a rational integer with $|t|=Z\ge2^{800}$. Put $H=\log Z$, $w=\mathbf{1}_{s=3}$ and
\[
 Q=\tfrac32,\qquad R_0=Q(3/4)^{1/4},\qquad
 \lambda=4(\sqrt{R_0}-1)>\tfrac{18}{25}.
\]
The last comparison follows from $(3/2)^4(3/4)>(59/50)^8$.

\begin{hypothesis}[Cyclic height input]\label{hyp:cyclic}
For such a $t$, choose real gains $g_s$ with finite support. At each prime allow either of the following choices.
\begin{enumerate}
\item With $e=0$ if $s\nmid t$ and $e=1$ otherwise, take
\[
  g_s\le -w/2+\min(0,v_s(t)/3-e).
\]
\item With $m=v_s(t-1)\ge1+3w/2$, take
\[
  g_s\le w+\lambda(m-1-3w/2).
\]
\end{enumerate}
Then
\begin{equation}\label{eq:height}
             \sum_s g_s\log s\le\tfrac23 H+3.
\end{equation}
\end{hypothesis}

To obtain this statement from \cite[Theorem 2.1]{Hotta}, set $\alpha=t$, $\beta=1$ and take its parameter $q=Q$. Both inputs are nonzero algebraic integers. The ratio $t\ne\pm1$ has no other conjugates. All denominator allowances can be zero. At every complex embedding the required bound is met by
\[
 A_*=\tfrac23H+\log2\ge9,\qquad
 \log(1+Z^{2/3})\le A_*.
\]
The first choice above is the inactive condition by \eqref{eq:jet}. In the second choice $m>3w/2$, and \eqref{eq:jet} for $t-1$ supplies the jet estimate at every embedding. In the active condition use $j=0$ and $c=d=m-1-3w/2$. These parameters are nonnegative, with $d=L_0(m)-1$ in the notation of \cite{Hotta}. Substitution gives $2f_0=w$ and $\Phi_0(c,d)=\lambda d$. At $m=1,w=0$ the light condition also gives zero. Finally the correction term of that theorem satisfies
\[
 B(3/2)=8\log(3/2)+2\log2-4.83<0.
\]
The upper bound is consequently at most $A_*+\tfrac32\log3<\tfrac23H+3$. This verifies the specialization assuming the cited theorem.

\subsection{Application to neighbours of prime powers}

\begin{proposition}\label{prop:height}
Assume Hypothesis~\ref{hyp:cyclic}. Let $p$ be an odd prime, $L\ge4$, $Z\in\{p^L,2p^L\}$ and $Z\ge2^{800}$. For $N=Z\pm1$ with $4\nmid N$,
\begin{equation}\label{eq:rad}
                 \log\rodd(N)>\tfrac{2}{27}\log Z-10.
\end{equation}
In particular Hypothesis~\ref{hyp:rad} holds.
\end{proposition}
\begin{proof}
Choose $t=Z$ for $N=Z-1$ and $t=-Z$ for $N=Z+1$, so $|t-1|=N$ for either sign. Put $H=\log Z$ and $M=\rodd(N)$. At $s\mid N$ with $m=v_s(N)$ we may take
\[
                      g_s=\tfrac{18}{25}(m-1)-2w.
\]
For $s\ne3$ this follows from the second choice in Hypothesis~\ref{hyp:cyclic}. At $s=3$ and $m\ge3$ that choice allows $1+\lambda(m-5/2)$, which suffices. For $s=3$ and $m=1,2$, the first choice allows $-1/2$ since $3\nmid t$.

At $s\nmid N$ use the first choice with equality. The prime $p$ has $v_p(t)=L\ge4$ and hence incurs only the possible loss $w/2$. If $2\mid Z$ then $v_2(t)=1$, costing $2/3$ at 2. All other primes outside $N$ contribute at worst $-w/2$. The loss at 3 is counted only once. Since $N\ge Z/2$ and $\rad(N)\le2M$, we obtain
\[
 \tfrac{18}{25}\big(H-\log(4M)\big)-2\log3-\tfrac23\log2
 \le\sum_s g_s\log s\le\tfrac23 H+3.
\]
Rearranging yields
\[
 \log M\ge\tfrac{2}{27}H-\log4-
 \tfrac{25}{18}\big(3+2\log3+\tfrac23\log2\big)
 >\tfrac{2}{27}H-10.
\]
Here $\log2<0.70$ and $\log3<1.10$ suffice. For $H\ge1200\log2$ this exceeds $H/24$, proving the hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Combine Corollary~\ref{cor:reduce} and Proposition~\ref{prop:height}.
\end{proof}

In fact \eqref{eq:rad} already rules out repetitions at $h=\log_2 Z\ge800$. The difference $(2h/27-1-\sqrt{2h})\log2$ exceeds 10 at 800 and increases thereafter. The extra finite range permits an alternative input. Assume the statement of Ju \cite[Proposition 6.2]{Ju} only for consecutive triples $1+b=c$ with $c\ge2^{1200}$. For $Z,N$ in Hypothesis~\ref{hyp:rad} put $c=\max(Z,N)$, $b=c-1$. Then
\[
       Z^{1/3}\le c^{1/3}<\rad(bc)=2p\rodd(N)
       \le2Z^{1/4}\rodd(N).
\]
This gives $\rodd(N)>Z^{1/12}/2\ge Z^{1/24}$. Both external routes use spectral height estimates. Neither is required for the finite result.

\section*{Acknowledgments and disclosure}
The author thanks Zeng, Pint\'er, Fu and Tian \cite{ZPFT} for formulating the problem and providing explicit examples. The question arose here while studying coincidences of prime supports in consecutive integers. The author directed the investigation using OpenAI's ChatGPT. AI systems developed the arguments, drafted the text, wrote the verification programs and carried out adversarial checks. The computational comparisons below are separate implementations within this workflow. They do not constitute external review or a formal verification in a proof assistant.

\appendix
\section{Reproducing the finite calculation}\label{sec:checks}

This appendix specifies the calculation independently of any supplied files. All endpoints and power tests use integers. Write $F(x)$ for the set of distinct prime divisors of $x$. Let $\mathcal P$ be the union of all pairs of distinct elements of $F(2^j+\eps)$, for $4\le j\le80$ and $\eps=\pm1$. Retain each pair only once with $q<r$ and recover $k_0$ by taking the minimum of the contributing $j$.

\paragraph{Factor verification.}
The 154 factorizations can be verified by repeated division. For each listed prime $s>2$ one can certify primality by giving the prime divisors of $s-1$ recursively and a witness $a$ with
\[
 a^{s-1}\equiv1\pmod s,\qquad
 \gcd\big(a^{(s-1)/v}-1,s\big)=1
 \quad(v\in F(s-1)).
\]
The order of $a$ modulo any prime divisor of $s$ is then $s-1$, forcing that divisor to equal $s$. The recursion terminates at 2. There were 319 distinct odd primes in the resulting certificate, including auxiliary primes.

\paragraph{Small exponents.}
For each pair in $\mathcal P$ use the following finite sets of tests. For every $b\ge1$ with $q^b r<2^{1202}$, increase $c$ from 1 while $Y=q^b r^c<2^{1202}$. With this $Y$ form
\begin{align*}
 \mathcal A_Y &= \{(2Y\pm1,L):4\le L\le80,\ k_0\mid L\},\\
 \mathcal B_Y &= \{((Y+\eps)/2,L):k_0<L\le80,\ 
                  \eps=\pm1,\ Y+\eps\equiv2\pmod4\}.
\end{align*}
For each $(x,L)$ the rejection test is $u^L<x<(u+1)^L$, where $u=\lfloor x^{1/L}\rfloor$. The first implementation skips $x$ that fail the GNU MP perfect-power predicate and uses exact integer roots for the rest. A second implementation avoids both operations. For each modulus $m$ below it tabulates $\{z^L\bmod m:0\le z<m\}$, then rejects $x$ if its residue is missing for any $m$. The moduli need not be prime.
\[
\begin{array}{rrrrrrr}
9241&7411&10949&10789&9547&9323&8663\\
7103&6863&6971&6007&8741&7193&9103\\
11093&9461&6679&4759&7639&7243&3359\\
5531&8867&8179&3527&3923&7907&4271\\
9929&2699&10903&3191&6449&8807&8171\\
8693&5171&10739&8419&8237&4423&9199
\end{array}
\]
Integer bisection between 1 and $2^{\lceil d/L\rceil}$, with $d$ the binary length of $x$, gives the strict inequalities above for every surviving pair. The counts include occurrences across different products.
\[
\begin{array}{lrrr}
 &\text{Tests}&\text{After residues}&\text{Exact powers}\\ \hline
 \mathcal A_Y&80\,659\,968&0&0\\
 \mathcal B_Y&554\,216\,617&73&0
\end{array}
\]

\paragraph{Large exponents and a changed division point.}
We repeated the calculation with the two ranges split at 63 instead of 80. For $4\le L\le63$ trial division of the integers $2^j\pm1$ gave 493 pairs, $11\,672\,103$ products and 48 odd perfect-power occurrences, again with zero eligible roots.

For $L\ge64$ we have $p<2^{1200/64}<2^{19}$ and $L\le757$, since $3^{758}>2^{1200}$. In this run we replaced coverage by a weaker necessary condition. For each $64\le L\le757$ and odd prime $p<2^{19}$ with $p^L<2^{1200}$, form
\[
 D_L=4^L-1,\qquad P_L=\prod_{j=1}^{L-1}(4^j-1).
\]
For each odd $u=(p^L\pm1)/2$ test $u\mid D_L^{1202}$. For each $u=2p^L\pm1$ test $u\mid P_L^{1202}$. A genuine candidate would pass since $2^j\pm1$ divides $4^j-1$ and every exponent of a prime in $u<2^{1202}$ is less than 1202. The product test even allows different primes to use different $j$. Modular exponentiation gave no successes among $270\,502$ pairs $(p,L)$.

\end{document}